\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Clique numbers of zero-divisor graphs of matrices over local rings with square-zero maximal ideal},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}

\title{Clique numbers of zero-divisor graphs of matrices\\ over local rings with square-zero maximal ideal}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $R$ be a finite commutative local ring whose maximal ideal $\mathfrak m$ is nonzero with $\mathfrak m^2=0$, and let $q=|R/\mathfrak m|$ and $\mu=|\mathfrak m|$. We show that for every $n\ge2$ the clique number of the zero-divisor graph of $M_n(R)$ is at most $(2+8n2^n)\,\mu^{n^2}$, and that it equals $\mu^{n^2}-1$ whenever $q\ge 5+8n2^n$: for a large residue field the obvious clique $M_n(\mathfrak m)\setminus\{0\}$ is a largest one. The proof groups the members of a clique by their reduction modulo $\mathfrak m$ and shows that the lifts of a square-zero reduction of rank $r$, which form a tournament, have at most $\mu^{(n-r)^2}+6$ elements. If $\mathfrak m$ is not principal, the equality $\omega=\mu^{n^2}-1$ holds for every $q$; with known results on chain rings this gives it for $n\in\{2,3,4\}$ and all such $R$. Theorem~1 is formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For a ring $A$ let $\Gamma(A)$ be the graph whose vertices are the nonzero zero divisors of $A$, two distinct vertices $x,y$ being adjacent if $xy=0$ or $yx=0$, and let $\omega$ be its clique number. Clique numbers of zero-divisor graphs have been studied since Beck~\cite{beck}; for matrix rings see Akbari and Mohammadian~\cite{am}, who treat the directed graph. For $M_n(\F_q)$ with $n$ fixed, $\omega$ has order $q^{\lfloor n^2/4\rfloor}$~\cite{field}. For finite chain rings of any length, $\omega(\Gamma(M_n(R)))$ is known exactly for $n=2$~\cite{two,chain} and for $n\in\{3,4\}$~\cite{chain}; when $\mathfrak m\ne0=\mathfrak m^2$ and $q$ is the order of the residue field, it equals $q^{n^2}-1$ for these $n$. Here we treat every $n$, and every finite local ring with $\mathfrak m^2=0$, principal or not.

Throughout, $R$, $\mathfrak m\ne0$, $q$ and $\mu$ are as in the abstract, $F=R/\mathfrak m$ and $c_n=1+8n2^n$. Note that $\mu\ge q$, as $\mathfrak m$ is a nonzero vector space over $F$.

\begin{theorem}\label{main}
For all $n\ge2$,
\[\mu^{n^2}-1\ \le\ \omega(\Gamma(M_n(R)))\ \le\ (1+c_n)\,\mu^{n^2},\]
and $\omega(\Gamma(M_n(R)))=\mu^{n^2}-1$ if $q\ge c_n+4$. If $\mathfrak m$ is not a principal ideal, then $\omega(\Gamma(M_n(R)))=\mu^{n^2}-1$ for every $q$.
\end{theorem}

The lower bound is clear: the product of any two matrices with entries in $\mathfrak m$ is zero. \begin{corollary}\label{small}
If $n\in\{2,3,4\}$, then $\omega(\Gamma(M_n(R)))=\mu^{n^2}-1$.
\end{corollary}
\begin{proof}
If $\mathfrak m$ is not principal this is part of Theorem~\ref{main}. If $\mathfrak m$ is principal, then $R$ is a chain ring of length $2$ with $\mu=q$, and the formula is in~\cite{two} for $n=2$ and in~\cite{chain} for $n\in\{3,4\}$.
\end{proof}

For principal $\mathfrak m$ and $n\ge5$ we do not know whether the condition on $q$ can be removed. (Version~3 of this note also gave bounds for $2\times2$ matrices over chain rings. They are weaker than the exact formula of~\cite{two} and have been removed.)

\section{Three lemmas}
Let $D$ be a \emph{clique} in $M_n(R)$: distinct $x,y\in D$ satisfy $xy=0$ or $yx=0$.

\begin{lemma}\label{tour}
Let $T$ be a finite set and $a,e\colon T\to X$ maps such that $a(t)=e(u)$ or $a(u)=e(t)$ for all distinct $t,u\in T$. If at most $K$ elements of $T$ satisfy $a(t)=e(t)=c$, for each $c\in X$, then $|T|\le K+4$.
\end{lemma}
\begin{proof}
Suppose first that $a(u)=e(u)=c$ for some $u$. Every $t$ has $a(t)=c$ or $e(t)=c$. Two elements with $a=c$ and $e\ne c$ violate the hypothesis, so there is at most one; similarly for $e=c$ and $a\ne c$. Hence $|T|\le K+2$. Now suppose that no $t$ has $a(t)=e(t)$ and fix $t_0\in T$. Every $t\ne t_0$ has $a(t)=e(t_0)$ or $e(t)=a(t_0)$. Two distinct elements with $a=e(t_0)$ would have, by the hypothesis, $e=e(t_0)=a$ for one of them, which is excluded. So there is at most one such element, and similarly at most one with $e=a(t_0)$. Hence $|T|\le3$.
\end{proof}

\begin{lemma}\label{lift}
Let $E\in M_n(F)$ have rank $r$ and $E^2=0$. There are $A,B'\in R^{n\times r}$ and $B,A'\in R^{r\times n}$ with $A'A=1=BB'$, $BA=0$ and $AB\equiv E\pmod{\mathfrak m}$.
\end{lemma}
\begin{proof}
Write $E=\bar A\bar B$ with $\bar A$ injective and $\bar B$ surjective; then $E^2=0$ gives $\bar B\bar A=0$. Lift $\bar A$ to $A$ and a left inverse of $\bar A$ to $A_1$. As $A_1A$ is invertible, $A'=(A_1A)^{-1}A_1$ satisfies $A'A=1$ and still lifts a left inverse of $\bar A$. Let $B_0$ lift $\bar B$ and put $B=B_0(1-AA')$. Then $BA=0$ and $B$ reduces to $\bar B-\bar B\bar A\bar A'=\bar B$. Being surjective modulo $\mathfrak m$, $B$ has a right inverse $B'$.
\end{proof}

\begin{lemma}\label{fibre}
Let $E$ be as in Lemma~\ref{lift} and let $T$ be a clique of matrices which reduce to $E$. Then $|T|\le\mu^{(n-r)^2}+6$.
\end{lemma}
\begin{proof}
Take $A,B,A',B'$ as in Lemma~\ref{lift} and put $\tilde E=AB$, so $\tilde E^2=0$. Write $y\in T$ as $y=\tilde E+w_y$ with $w_y\in M_n(\mathfrak m)$. Since $\mathfrak m^2=0$, for $y,z\in T$ we have $yz=\tilde Ew_z+w_y\tilde E$. Put $a_y=A'w_yA$ and $e_y=-Bw_yB'$. Suppose $yz=0$, that is, $ABw_z+w_yAB=0$. Multiplying by $B'$ on the right gives $w_yA=Ae_z$, hence $a_y=e_z$ and $w_yA=Aa_y$. Multiplying by $A'$ on the left gives $Bw_z+a_yB=0$; multiplying this by $B'$ shows $e_z=a_y$ again, and then $Bw_z=-e_zB$.

At most one $y\in T$ has $yz\ne0$ for all $z\ne y$, since two such elements would not be adjacent; likewise at most one has $zy\ne0$ for all $z\ne y$. Let $U$ consist of the remaining elements of $T$. Each $y\in U$ satisfies $yz=0$ for some $z$ and $uy=0$ for some $u$, hence
\[w_yA=Aa_y,\qquad Bw_y=-e_yB,\]
and for distinct $y,z\in U$ we have $a_y=e_z$ or $a_z=e_y$. If $y,z\in U$ satisfy $a_y=e_y=a_z=e_z$, then $d=w_y-w_z\in M_n(\mathfrak m)$ satisfies $dA=0$ and $Bd=0$. Since $A$ is split injective, $B$ is surjective and $BA=0$, and $R$ is local, there is $g\in\mathrm{GL}_n(R)$ such that $gA$ consists of the first $r$ unit columns and $Bg^{-1}$ of the last $r$ unit rows. So $gdg^{-1}$ has zero first $r$ columns and zero last $r$ rows, and there are at most $\mu^{(n-r)^2}$ such $d$. By Lemma~\ref{tour}, $|U|\le\mu^{(n-r)^2}+4$.
\end{proof}

\section{Proof of Theorem~\ref{main}}
Let $D$ be a clique not containing $0$, let $D_0=D\cap M_n(\mathfrak m)$ and $D_1=D\setminus D_0$. Then $|D_0|\le\mu^{n^2}-1$. We show that
\begin{equation}\label{unit}q\,|D_1|\le c_n\,\mu^{n^2}.\end{equation}
The reductions modulo $\mathfrak m$ of the members of $D_1$ are nonzero, and two distinct ones have product zero in one order. If the reduction $E$ satisfies $E^2\ne0$, only one member of $D_1$ reduces to $E$, as two of them would be adjacent and would give $E^2=0$. At most one reduction has rank $>n/2$ among those with $E^2\ne0$, since $XY=0$ forces $\operatorname{rank}X+\operatorname{rank}Y\le n$; and a square-zero matrix has rank $\le n/2$. The number of matrices in $M_n(F)$ of rank $r$ is at most $2^rq^{r(n-r)}\cdot q^{nr}$ (choose the image, one of at most $2^rq^{r(n-r)}$ subspaces, then the map onto it), and the number of square-zero ones is at most $2^rq^{r(n-r)}\cdot q^{r(n-r)}$. With Lemma~\ref{fibre},
\[|D_1|\le 1+\sum_{1\le r\le n/2}2^r\Big(q^{r(n-r)+nr}+q^{2r(n-r)}\big(\mu^{(n-r)^2}+6\big)\Big).\]
Multiply by $q\le\mu$. For $1\le r\le n/2$ we have $1+r(n-r)+nr\le n^2$, $1+2r(n-r)\le n^2$ and $(n-r)^2+2r(n-r)+1=n^2-r^2+1\le n^2$. So each summand contributes at most $8\cdot2^n\mu^{n^2}$, and \eqref{unit} follows. This gives the upper bound $(1+c_n)\mu^{n^2}$.

Finally let $q\ge c_n+4$. If $D_1=\emptyset$ then $|D|\le\mu^{n^2}-1$. Otherwise take $y\in D_1$, with a unit in position $(i,j)$. Each $w\in D_0$ satisfies $wy=0$ or $yw=0$. In the first case the $i$-th column of $w$ is determined by the other columns, in the second case the $j$-th row by the other rows. Hence $|D_0|\le2\mu^{n(n-1)}$, and $q|D_0|\le2\mu^{n^2}$ because $q\le\mu\le\mu^n$. By \eqref{unit},
\[q|D|\le(c_n+2)\mu^{n^2}\le(q-2)\mu^{n^2},\]
so $|D|\le\mu^{n^2}-2\mu^{n^2}/q<\mu^{n^2}-1$.

\emph{Non-principal $\mathfrak m$.} Here $\mathfrak m$ has dimension at least $2$ over $F$, so $\mu\ge q^2\ge4$. Put $P=\mu^{n(n-1)}$. As before, $|D|\le\mu^{n^2}-1$ if $D_1=\emptyset$, and otherwise $|D_0|\le2P$. In the bound for $|D_1|$ above let $1\le r\le n/2$ and $s=n-r$. Since $q^2\le\mu$, we have $q^{rs+nr}=q^{2rs+r^2}\le P$, because $2rs+r^2\le2n(n-1)$; $q^{2rs}\mu^{s^2}\le\mu^{rs+s^2}=\mu^{ns}\le P$; and $6q^{2rs}\le6\mu^{rs}\le 2P$, because $rs\le n(n-1)-1$ and $\mu\ge4$. Hence the summand for $r$ is at most $4P\cdot2^r$, and $|D_1|\le1+4P(2^n-1)$. Therefore
\[|D|\le(4\cdot2^n-2)P+1\le\mu^{n}P-2P+1\le\mu^{n^2}-1,\]
as $\mu^n\ge4^n\ge4\cdot2^n$. \qed

\section{Formal verification}
Theorem~\ref{main} is verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 (Corollary~\ref{small} also uses the cited results), in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{eb384bf0d118ecc377eada30ae6f0e796127370f}
\end{center}
in the file \path{Proofs/ZdgSqZero.lean}, as the following four declarations of the namespace \texttt{ZdgSqZero}:
\begin{center}
\path{le_cliqueNum}, \quad \path{cliqueNum_le}, \quad \path{cliqueNum_eq}, \quad \path{cliqueNum_eq_of_not_principal}.
\end{center}
Building the file \path{Proofs/Check/ZdgSqZero.lean} prints their axioms: only \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}